\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Optimal levels of almost primes and monotone crossings of translated Erd\H os sums},pdfauthor={Alexandr Martinevski},
  pdfsubject={Preprint, CC BY 4.0},pdfkeywords={Almost primes, primitive sets, Dirichlet series, translated Erd\H os sums, Poisson approximation},
  pdfdisplaydoctitle=true,bookmarksopen=false,pdfcreator={},pdfproducer={}}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\rpart}{\operatorname{Re}}
\title{Optimal levels of almost primes and monotone\\ crossings of translated Erd\H os sums}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{28 December 2026}
\AddToHook{env/thebibliography/begin}{\small}
\AddToHook{env/thebibliography/after}{\normalsize}
\AddToHook{cmd/thebibliography/after}{\raggedright\setlength{\itemsep}{0.5pt}\addcontentsline{toc}{section}{References}}
\begin{document}
\maketitle
\noindent\small\textbf{DOI:} \href{https://doi.org/10.5281/zenodo.25723150}{10.5281/zenodo.25723150}\normalsize\par\smallskip
\begin{abstract}
As the Dirichlet exponent decreases to one, every level of almost
primes wins in turn. After integration against $e^{-ht}$ only the endpoints
of any finite set of levels can win. For the first $N$ levels, the gain from choosing the level
separately at each exponent is asymptotic to $\sqrt{2N/\pi}$ for
fixed $h$. We give a uniform formula for all $h\ge0$, including
the transition near $\log(1+h)=N$, and a cubic law on intervals as short as two consecutive ranks.
An estimate with vanishing relative error extends beyond the transition. The shifts where a translated
Erd\H os sum equals the prime sum decrease strictly to their limit.
We determine the crossing displacement and the unshifted deficit
through order $2^{-k}/k$, extend the expansion to shifts of order $k$,
and obtain a Poisson approximation for derivatives of growing order.
\end{abstract}

\section{Which level wins?}
Let $\N=\{1,2,\ldots\}$. For a set of primes $P$ put
$\Omega_P(n)=\sum_{p\in P}v_p(n)$, counting multiplicities, and
write $\Omega(n)$ for the count over all primes. For $s>1$ and $h\ge0$ write, initially over all primes,
\[
 H_k(s)=\sum_{\Omega(n)=k}n^{-s},\qquad
 f_k(h)=\sum_{\Omega(n)=k}\frac1{n(\log n+h)}\quad(k\ge1).
\]
They are related by
$f_k(h)=\int_0^\infty e^{-ht}H_k(1+t)\dd t$. Section~\ref{sec:price}
compares the two orders of maximization and integration uniformly in $h$.

Which $k\ge1$ maximizes $H_k(s)$? Gorodetsky, Lichtman and Wong \cite[Remark~4]{GLW} pose this question below the first change of level. Theorem~\ref{thm:primitive} and Corollary~\ref{cor:two} determine all adjacent transitions $\sigma_j$, with just two candidate levels at any fixed $s$. They also give the optimum among primitive sets. The crossings $\tau_k$ compare each level to the fixed prime level. For an extremal theorem on odd primitive sets with weight $1/(n\log n)$ see Alexeev et al.\ \cite[Theorem~1.3]{ABL}.

Lichtman \cite[\S2]{Lic} and Laib \cite[p.~485]{Lai} discuss the shifts $h_k$
at which $f_k(h_k)=f_1(h_k)$. We locate the five adjacent switches, classify the winning
rank on every finite set and deduce $h_2>h_3>\cdots>h_\infty$.
The resulting cost formula applies even to two consecutive ranks
(Corollary~\ref{cor:window}). Near the transition
we obtain a cubic law (Corollary~\ref{cor:cubic}).

Sections~2--5 give the selection rules and their cost.
Section~\ref{sec:quant} returns to the rate of convergence of the crossings.
Gorodetsky, Lichtman and Wong \cite[Theorem~2]{GLW} determined the leading
coefficient of $1-f_k(0)$ with error $O(2^{-k}k\log(k+1))$.
We compute the terms through order $2^{-k}/k$ for bounded shifts.
A change of rank and a quadratic correction then describe moving shifts.
For higher derivatives we locate a Poisson transition at
$2\log((k\log 2+h)/(m-1))\sim k$, uniformly even for growing $m=o(k)$.
The proofs of the two uniform expansions are in Appendices~\ref{app:fp}
and~\ref{app:poisson}. The selection rules require neither expansion.

\section{Rank weights and a divisibility chain}\label{sec:chain}
On the integers generated by $P$ put
\[
  H_j(s)=\sum_{\substack{\Omega_P(n)=j\\p\mid n\Rightarrow p\in P}}n^{-s},
  \qquad \Lambda_i(s)=\sum_{p\in P}p^{-is},\qquad H_0(s)=1.
\]
Write $Z_P(s)=\sum_{j\ge0}H_j(s)=\prod_{p\in P}(1-p^{-s})^{-1}$.
Under $\pi_s(n)=n^{-s}/\zeta(s)$ on $\N$, summing out the other primes
gives $\Pr(\Omega_P=j)=H_j(s)/Z_P(s)$, the rank law used in
\cite[Theorem~7.4]{Arithmetic}. For all primes $Z_P(s)=\zeta(s)$.

For finite nonempty $P$ the independent geometric exponents of ratios
$p^{-s}$ have log-concave masses on $\{0,1,\ldots\}$. By
\cite[Lemma~7.3]{Arithmetic} we may therefore sample $n_j$ with
probability $n_j^{-s}/H_j(s)$ at rank $j$ so that $n_{j+1}/n_j$
is always a prime. For the underlying discrete monotonicity principle
see \cite[Theorem~6.1 and Remark~6.2]{SW}.

\section{Optimal levels for primitive sets}\label{sec:primitive}
A primitive set contains no two distinct integers one of which divides
the other. We restrict to integers generated by $P$ of rank at least
$r\ge1$, thus excluding rank zero.
Banks and Martin \cite[Theorem~6]{BM} give a sufficient condition for the first allowed rank to be optimal. We follow the optimum through all changes of rank.

\begin{theorem}\label{thm:primitive}
Suppose $\sum_{p\in P}1/p=\infty$. The greatest weight $\sum_{n\in A}n^{-s}$ of a primitive set in these ranks is $\max_{j\ge r}H_j(s)$. For every $j\ge r$ there is exactly one $\sigma_j>1$ with $H_j(\sigma_j)=H_{j+1}(\sigma_j)$. These exponents decrease strictly to $1$. Set $\sigma_{r-1}=+\infty$ as an endpoint convention. Rank $j$ alone maximizes the rank weight for $\sigma_j<s<\sigma_{j-1}$. At $\sigma_j$ the optimum has a corner with right derivative minus left derivative at least $(\log\min P)H_j(\sigma_j)$. Moreover,
\[
 \Lambda_1(\sigma_j)=j+1-\sum_{p\in P}\frac1{p(p-1)}+O(1/j).
\]
For $P$ the set of all primes this gives
\[
 \sigma_j-1=
 \exp\left(-j-1+\sum_{p}\sum_{i\ge2}\frac{1-1/i}{p^i}\right)\big(1+O(1/j)\big).
\]
\end{theorem}
\begin{proof}
The chain of Section~\ref{sec:chain} meets $A$ at most once. Thus
$\sum_{n\in A}n^{-s}/H_{\Omega_P(n)}(s)\le1$ for finite $P$.
Exhausting $P$ gives the bound first for each finite subset of $A$,
then for $A$ itself. A full level realizes the maximum.

Write $R_j=H_{j+1}/H_j$. On the finite chain let $\omega(n)$ count
distinct prime divisors. Dividing by each possible prime factor gives
$\mathbb E\omega(n_j)=\Lambda_1/R_{j-1}$ for $j\ge1$.
This count never decreases and increases whenever $n_{j+1}$ is squarefree.
For each fixed $j$, the probability of any one product of $j+1$ distinct
primes of $P$ tends to a positive limit under exhaustion. Hence
$R_j<R_{j-1}$ for the infinite set $P$. On the finite chain we also have
\[
 -(\log R_j)'(s)=\mathbb E(\log n_{j+1}-\log n_j)\ge\log\min P
\]
since each step multiplies by a prime. Exhaust $P$ using absolute convergence of the series and their derivatives. Thus $R_j$ decreases strictly and tends to zero at infinity. The generating product $\prod_{p\in P}(1-zp^{-s})^{-1}$ gives
\[
 (j+1)H_{j+1}=\sum_{i=1}^{j+1}\Lambda_i H_{j+1-i}.
\]
It follows that $R_j\ge\Lambda_1/(j+1)$, which tends to infinity at the other endpoint. The strict ordering of the ratios gives all the asserted transitions. Their limit is one since $\sum H_j(s)<\infty$ for every $s>1$. The derivative estimate at equality gives the corner size.

At $s=\sigma_j$ divide the recurrence by $H_j$. Every quotient on the right is at most one by maximality. Hence
$0\le j+1-\Lambda_1(\sigma_j)\le\sum_{p\in P}1/(p(p-1))$.
No local limit estimate is needed. Write $C_0=\sum_{p\in P}1/(p(p-1))$. At the crossing, for $1\le m\le j$ the recurrence and the increase up to $j$ give
\[
 1\le H_m/H_{m-1}\le(\Lambda_1+C_0)/m\le(j+1+C_0)/m .
\]
Thus, with $E_j=\Lambda_1(\sigma_j)-j-1+C_0$,
\[
 0\le E_j\le
 \frac{\sum_{i\ge2}((i-1)C_0+i(i-1)/2)\Lambda_i(1)}{j+1+C_0}
 +\frac{\sum_{i\ge2}(-\Lambda_i'(1))}{e^{j+1-C_0}-1}.
\]
Indeed the error $1-H_{j+1-i}/H_j$ is at most the sum of the deficits of $i-1$ reciprocal ratios, giving the first summand by the recurrence. For $i>j+1$ the same bound dominates one. The second follows by the mean value theorem and $\Lambda_1(s)\le\log\zeta(s)\le\log(1+1/(s-1))$. All numerator sums converge. For all primes use
$\log\zeta(s)=\Lambda_1(s)+\sum_{i\ge2}\Lambda_i(s)/i$ and $(s-1)\zeta(s)=1+O(s-1)$.
\end{proof}

\begin{corollary}[Two candidate levels]\label{cor:two}
With $\lambda=\Lambda_1(s)$ the best rank among $j\ge1$ is among
$\lfloor\lambda\rfloor,\lfloor\lambda\rfloor+1$, discarding zero. Both are optimal exactly at a tie.
\end{corollary}
\begin{proof}
If rank $1$ wins, $2H_2=\lambda^2+\Lambda_2\le2\lambda$, hence $\lambda<2$. If a rank $j\ge2$ wins then the ratios force $H_1>H_0$, so $H_j$ is a maximum even including rank zero. Apply the recurrence at $j$ and $j-1$ to get
\[
  \lambda< j+1,\qquad
  j\le\lambda+\sum_{p\in P}\frac{p^{-2s}}{1-p^{-s}}
   <\lambda+\sum_{n\ge2}\frac1{n(n-1)}=\lambda+1 .
\]
This proves the claim.
\end{proof}

\subsection{What integration preserves}
From now on take all primes. The integral defining $f_j$ converges
since $H_j\le\Lambda_1^j$ near $s=1$ and $n\ge2^j$ at infinity.
We shall use the regular factor
\begin{equation}\label{eq:regular}
 E(t,z)=\big(t\zeta(1+t)\big)^z\prod_p\frac{(1-p^{-1-t})^z}{1-zp^{-1-t}},
 \qquad \sum_{j\ge0}H_j(1+t)z^j=t^{-z}E(t,z).
\end{equation}
On compact subsets of $|z|<2$ this factor is analytic near $t=0$,
since the first powers of $p^{-1-t}$ cancel. In particular $E(0,1)=1$.

\begin{lemma}\label{lem:ratio}
For $1\le i<j$ the ratio $f_j/f_i$ increases strictly to infinity on $h\ge0$.
On bounded $h$-intervals, $f_j(h)=1+O_b(b^{-j})$ for each $1<b<2$.
\end{lemma}
\begin{proof}
The ratio is the mean of the strictly decreasing $H_j/H_i$ under
the density proportional to $e^{-ht}H_i(1+t)$. Its derivative is
the negative covariance with $t$, strictly positive by taking two
independent copies. These measures concentrate at zero as $h\to\infty$,
where $H_j/H_i\to\infty$.

For $|z|<1$ sum the Laplace integrals. On $0<t<1$ subtract
$t^{-z}E(0,z)$ from $e^{-ht}t^{-z}E(t,z)$. The extra factor $t$
in the difference gives an integral analytic on $|z|<2$.
On $t\ge1$ the series without its constant term is $O_b(2^{-t})$
for $|z|\le b$ by the Euler product. Thus
$\sum_{j\ge1} f_j(h)z^j-1/(1-z)$ is analytic on $|z|<2$,
locally bounded uniformly for bounded $h$. Apply Cauchy's estimate.
\end{proof}

\section{Which levels survive integration?}
The ratios in Lemma~\ref{lem:ratio} reduce all shifts to comparisons at
five fixed arguments. In particular we need the growth at zero proved
by Padhi \cite[Theorem~1.1]{Pad}. Appendix~\ref{app:init} gives a separate
proof using the time spent at each rank by the odd part.

\begin{theorem}\label{thm:all}
There are exactly five positive shifts $\alpha_j$ at which neighbours
$f_j,f_{j+1}$ agree, one for each $1\le j\le5$, and
\[
 \alpha_1>1>\alpha_2>3/4>\alpha_3>1/2>\alpha_4>1/5>\alpha_5>0.
\]
For every finite nonempty set $S$ of positive ranks and $h\ge0$,
only $\min S$ and $\max S$ can maximize $f_j(h)$ over $j\in S$.
For endpoints $m<N$ a switch from $m$ to $N$ occurs precisely when
\[
 m\le3,\qquad\text{or}\quad m=4,\ N\le10,
 \qquad\text{or}\quad (m,N)=(5,6).
\]
Otherwise $N$ always wins. For each fixed $m$ the switch decreases
strictly with $N$ wherever it exists. In particular the roots
$f_k(h_k)=f_1(h_k)$ for $k\ge2$ and $f_1(h_\infty)=1$ are unique and
\[
 h_2>1>h_3>h_4>\cdots>h_\infty>3/4,\qquad h_k\longrightarrow h_\infty .
\]
\end{theorem}

\begin{lemma}\label{lem:initial}
At zero, $f_6<f_7<\cdots\to1$, $f_{10}<f_4<f_{11}$,
$f_6<f_5<f_7$ and $f_3>1$. Also $f_1(3/4)>1$ and $f_1(1)<f_3(1)$.
For $(c_1,c_2,c_3,c_4)=(1,3/4,1/2,1/5)$,
\[
 f_j(c_j)>f_{j+1}(c_j)<f_{j+2}(c_j)\qquad(1\le j\le4).
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Each ratio $f_{j+1}/f_j$ increases to infinity. The signs in
Lemma~\ref{lem:initial} bracket its crossing for $j\le5$ and exclude
a crossing thereafter. Thus the sequence in $j$ first decreases,
then increases, with a possible adjacent tie only at the minimum. This excludes every interior maximizer, even with gaps.

A switch exists exactly when $f_m(0)>f_N(0)$. In particular this recovers the strict prime optimum at zero shift \cite{Zha}.
The list follows from
Lemma~\ref{lem:initial} and $f_1(0)>f_2(0)>f_3(0)$.
At the switch every intermediate rank is strictly below $m$, so its
switch against $m$ comes later. In particular $h_3<1<h_2$.
For $k\ge3$ we have $f_k(3/4)<1$ by strict increase to one.
Now $f_1$ decreases from above one at $3/4$ to zero and
$f_1(h_k)=f_k(h_k)\to1$ by Lemma~\ref{lem:ratio}.
\end{proof}

\section{Choosing a level before or after integration}\label{sec:price}

For all primes, $N\ge2$ and $h\ge0$, compare
\[
 A_N(h)=\int_0^\infty e^{-ht}\max_{1\le j\le N} H_j(1+t)\dd t,
 \qquad B_N(h)=\max_{1\le j\le N} f_j(h),\qquad \Delta_N=A_N-B_N.
\]
The loss of one full level $j$ is the pointwise maximum minus $H_j(1+t)$.
Its least integrated value is $\Delta_N$. As in \cite{Arithmetic}, the weights
are prescribed. The best single primitive set is a different problem.

The normalized loss is the value of a prescribed test in \cite[\S1]{Agree}.
Partition $t>0$ into the winning intervals $J_i$ of levels $1\le i\le N$,
ignoring ties. Put $a_{ij}=\int_{J_i}e^{-ht}H_j(1+t)\dd t$.
Each $a_{ii}>0$ by Theorem~\ref{thm:primitive}.
For a probability vector $x$ on levels take losses
$\ell_i(x)=1-\sum_j x_j a_{ij}/a_{ii}$ and weights $\pi_i=a_{ii}/A_N$.
Since $\sum_i a_{ij}=f_j$,
\[
 G(\pi)=\min_x\sum_i\pi_i\ell_i(x)=1-B_N/A_N=\Delta_N/A_N.
\]
A pure choice suffices by linearity. Equivalently, take the loss
vectors $\ell(x)$ in the finite identity of \cite[\S1]{Arithmetic}.
Then $g(\pi)=G(\pi)$ and $g(\mathbf e_i)=0$ for every coordinate vector.
Write $r=\max_\rho G(\rho)$, where $\rho$ ranges over all probability
vectors on the same rows.

\begin{corollary}[Only the endpoints survive]\label{cor:endpoints}
We have $B_N(h)=\max\{f_1(h),f_N(h)\}$. Below $h_N$ only level one
wins, above $h_N$ only level $N$ wins, and at $h_N$ precisely these two tie.
Thus $\sup_{j\ge1}f_j(h)=\max\{f_1(h),1\}$, with no maximizer for $h>h_\infty$.
For the above normalization,
\[
 G(\pi)=r\quad\Longleftrightarrow\quad N=2\ \text{and}\ h=h_2 .
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:all} gives the rule and strictness.
Now let $N\to\infty$ and use $f_j(h_\infty)<1$ for $j>1$.

Off the tie the best column $j$ is unique. Moving a little mass
from row $j$ (loss zero) to any other row (positive loss) increases
$G$ since that column stays best. For two rows the two mean payoffs
are affine functions of the first weight with opposite slopes.
Their maximum is minimized at equality, which holds for $\pi$ at $h_2$.
For $N\ge3$ Appendix~\ref{app:init} gives a transfer that decreases
both active payoffs at the tie.
\end{proof}

The rule also compares the two losses explicitly. Abbreviate $H_j=H_j(1+t)$
and put
\[
 P_j=\int_0^\infty e^{-ht}(H_{j+1}-H_j)_+\dd t,\qquad
 Q_j=\int_0^\infty e^{-ht}(H_j-H_{j+1})_+\dd t .
\]
By unimodality, climbing from either end to the maximum gives
$A_N=f_1+\sum_{j<N}P_j=f_N+\sum_{j<N}Q_j$, with sums starting at one.
Consequently
\begin{equation}\label{eq:jumps}
 \Delta_N=\min\left\{\sum_{j<N}P_j,\sum_{j<N}Q_j\right\}.
\end{equation}
Each integral is positive and strictly decreasing in $h$ because
adjacent levels cross. Thus $\Delta_N$ increases strictly in $N$ and
decreases strictly in $h$.
Equivalently, twice the cost is the integrated total variation across
ranks minus the absolute change between the two integrated endpoints,
\[
 2\Delta_N=\sum_{1\le j<N}\int_0^\infty e^{-ht}|H_{j+1}-H_j|\dd t-|f_N-f_1|.
\]
On either side of $h_N$ we have $(-1)^q\Delta_N^{(q)}>0$ for every
integer $q\ge0$, by differentiating the active sum. All moments exist
by the bounds at zero and infinity in Section~\ref{sec:primitive}.
There is one corner, with
$\Delta_N'(h_N+)-\Delta_N'(h_N-)=f'_1(h_N)-f'_N(h_N)<0$
by the positive ratio derivative in Lemma~\ref{lem:ratio}.

Put $y=\log(1+h)$, $d_v=(v-y)_+$ and let $\phi,\Phi$ be the standard
normal density and distribution function. For $v>0$ define
\[
 T(v,y)=2\phi(0)(\sqrt v-\sqrt y)_+-\Phi(d_v/\sqrt v)+\tfrac12 .
\]
The term depending on $h$ alone is most conveniently given by a convergent
series of errors in the successive increments.

\begin{theorem}[Cost of a common level]\label{thm:price}
Write $E_n^*=Q_{n-1}-T(n,y)+T(n-1,y)$ for $n\ge2$. Then
\[
 C_*(h)=\sum_{n\ge2}E_n^*-T(1,y)-(f_1(h)-1)_+
\]
is continuous and $O((1+y)^{-1/2})$. Uniformly for all $h\ge0$,
\begin{equation}\label{eq:cost}
 \Delta_N(h)=T(N,y)+C_*(h)+O(N^{-1/2}).
\end{equation}
In particular $A_N(h)\sim\Delta_N(h)\sim\sqrt{2N/\pi}$ at fixed $h$.
If $y=N-u\sqrt N+o(\sqrt N)$ for fixed $u\in\R$, then
\[
 \Delta_N(h)\ \longrightarrow\ F(u_+),\qquad
 F(z)=\int_0^z(\phi(0)-\phi(v))\dd v\quad(z\ge0).
\]
\end{theorem}
\begin{proof}
The main estimate, for an absolute $c>0$, is
\begin{equation}\label{eq:increment}
 |E_n^*|\ll n^{-3/2}(1+d_n e^{-c d_n^2/n})e^{-(y-n)_+}.
\end{equation}
Set $t=e^{-x}$, $w=e^{-ht}$, $g_j=tH_j(1+t)$ and
$b_n=-\log(\sigma_{n-1}-1)=n+O(1)$ by Theorem~\ref{thm:primitive}.
Then $Q_{n-1}=\int_{-\infty}^{b_n} w(g_{n-1}-g_n)\dd x$.
For $x\ge0$ put $p_j=e^{-x}x^j/j!$ ($p_{-1}=0$) and write
\[
 E(0,z)=\sum c_i z^i=1+(z-1)\sum e_i z^i,\qquad
 U_n(x)=\sum_{i=0}^n c_i p_{n-i}(x).
\]
Both coefficient sequences are $O((2/3)^i)$ by \eqref{eq:regular}.
Since $p'_j=p_{j-1}-p_j$, we have
\[
 U_n-p_n=\sum_{i=0}^n e_i p'_{n-i},\qquad
 g_{n-1}-g_n=U_n'+O((2/3)^n e^{-x/2}).
\]
The error and its $x$-derivative follow by Cauchy's bound on $|z|=3/2$
applied to $(z-1)e^{x(z-1)}(E(t,z)-E(0,z))$, since the last factor
and its derivative are $O(t)$. For $x<0$ the integral of $g_j$, $j\ge1$,
is at most $H_j(2)/(j\log2)\le(\zeta(2)-1)^j/(j\log2)$.
Thus for large $n$ we can integrate $wU_n'$ from $0$ to $b_n$ with
exponentially small error, also gaining $e^{-(y-n)_+}$ since
$w\ll e^{x-y}$ on $x\ge0$ and $w\le e^{-h}$ on $x<0$.

For $0\le x\le n+O(1)$ and $r=(n-x)_+$,
\begin{equation}\label{eq:twoest}
 |U_n-p_n|+|U'_n|\ll n^{-3/2}(1+r)e^{-cr^2/n}.
\end{equation}
Indeed, for $j=n-i\ge n/2$ use $p'_j=(j-x)p_{j-1}/j$.
Stirling's formula gives $p_{j-1}\ll n^{-1/2}e^{-(j-1-x)_+^2/(2n)}$
by $\log(1-u)+u\le-u^2/2$ for $0\le u<1$. For $i+1\le r/2$
this retains a Gaussian factor. For larger $i$ use the geometric
coefficient tail, with $|p'_j|\le2$ if $j<n/2$. We may decrease $c$.

If $y>n$, integrate \eqref{eq:twoest} with $w\ll e^{x-y}$ to get
\eqref{eq:increment}. Otherwise replace $w$ by $\one_{x>y}$.
The error is bounded by the right side of \eqref{eq:increment}, since
$|w-\one_{x>y}|\ll e^{-|x-y|}$ on $x\ge0$ and
$|r^2-d_n^2|\le2n|x-y|$, taking $c<1/4$.
Moving $b_n$ to $n$ and replacing $U_n$ by $p_n$ at both ends cost
the same by \eqref{eq:twoest}. Each successive difference in the list
\[
 Q_{n-1},\qquad p_n(n)-p_n(y),\qquad
 \frac{\phi(0)-\phi(d_n/\sqrt n)}{\sqrt n},\qquad T(n,y)-T(n-1,y)
\]
therefore has the required bound once we check the last two steps.
For the middle step use Stirling's formula and
$\log(p_n(y)/p_n(n))=-d_n^2/(2n)+O(d_n^3/n^2)$
with nonpositive remainder for $d_n\le n/2$.
For $d_n>n/2$ both tails are exponentially small. For the last step use
\[
 T_v=\frac{\phi(0)-\phi(d_v/\sqrt v)}{\sqrt v}
       +\frac{d_v}{2v^{3/2}}\phi(d_v/\sqrt v).
\]
On $[n-1,n]$ the second term and the variation of the first obey
the required bound by $|\phi'(z)|=z\phi(z)$ for $z\ge0$.
This proves \eqref{eq:increment}, the finitely many small $n$ being
covered by $Q_{n-1}(h)\le e^{-h\exp(-b_n)}Q_{n-1}(0)$.

In particular $|E_n^*|\ll1/n$ and
$\sum_{n>m}|E_n^*|\ll(1+\max(m,y))^{-1/2}$.
Indeed below $y$ sum the geometric tail, above $2y$ use $O(n^{-3/2})$,
and in between sum $d_n e^{-c d_n^2/(2y)}$ at cost $O(1+y)$.
This proves the assertions on $C_*$. Finally
$\Delta_N=\sum_{n=2}^N Q_{n-1}-(f_1-f_N)_+$.
The positive part may be replaced by $(f_1-1)_+$ with exponentially
small error by Lemma~\ref{lem:ratio} up to $h_2$, and both vanish
thereafter. Telescoping gives \eqref{eq:cost} and the two limits.
\end{proof}

\begin{corollary}[Any interval of ranks]\label{cor:window}
Write $A_{m,N},B_{m,N},\Delta_{m,N}$ for the same quantities restricted
to $m\le j\le N$.
Uniformly for $h\ge0$ and $2\le m<N$,
\begin{align}
 0\le \Delta_N-\Delta_m-\Delta_{m,N}
 &=\min(B_m,B_{m,N})-f_m=O_b(b^{-m})\quad(1<b<2),\label{eq:join}\\
 \Delta_{m,N}&=T(N,y)-T(m,y)
 +O\left(\min\left\{m^{-1/2},\frac{N-m}m\right\}\right).\label{eq:win}
\end{align}
In particular if $N-m=o(\sqrt m)$ and $y=m-u\sqrt m+o(\sqrt m)$
for fixed real $u$, then
\[
 \frac{\sqrt m}{N-m}\Delta_{m,N}\ \longrightarrow\ \phi(0)-\phi(u_+).
\]
\end{corollary}
\begin{proof}
The two pointwise maxima on $[1,m]$ and $[m,N]$ have minimum $H_m$
by unimodality. Thus $A_N=A_m+A_{m,N}-f_m$. Subtract
$B_N=\max(B_m,B_{m,N})$. For $h\ge h_m$ the defect vanishes since
$B_m=f_m$. For $h\le h_m\le h_2$, Lemma~\ref{lem:ratio} gives
$B_{m,N}-f_m=O_b(b^{-m})$. This proves \eqref{eq:join}.
For \eqref{eq:win} use
$\Delta_{m,N}=\sum_{m<n\le N}Q_{n-1}-(B_{m,N}-f_N)$.
The last difference is exponentially small in $m$ up to $h_2$ by
Lemma~\ref{lem:ratio}, and zero thereafter. Sum \eqref{eq:increment}
using both bounds on the errors from the proof of Theorem~\ref{thm:price}.
The formula for $T_v$ gives the limit.
\end{proof}

\begin{corollary}[Cubic transition]\label{cor:cubic}
Uniformly for $1\le m<N$ and $y\ge N-C\sqrt N$ with $C>0$ fixed,
\begin{align}
 \Delta_{m,N}
 &=F(d_N/\sqrt N)-F(d_m/\sqrt m)
   +O_C\left(\frac{(1+d_N)\min(N-m,1+d_N)}{N^{3/2}}\right).
 \label{eq:cubic}
\end{align}
For $d_N\to\infty$, $d_N=o(\sqrt N)$ set
$\beta_0=E_z(0,1)+\gamma-1/2$ and $\widetilde d_v=(v-y-\beta_0)_+$, where
$\gamma$ is Euler's constant. Uniformly in $m$,
\[
 \Delta_{m,N}=\frac{\widetilde d_N^3-\widetilde d_m^3}{6\sqrt{2\pi}\,N^{3/2}}
 \left(1+O\left(\frac1{d_N^2}+\frac{d_N^2}{N}\right)\right).
\]
A relative estimate also holds on the far side of the transition.
Put $z_n=h(\sigma_{n-1}-1)$ and $I_q(z)=\int_0^\infty v^q e^{-ze^v}\dd v$
for $z>0$, $q\ge0$. For $y\ge N-C\sqrt N$, as $N\to\infty$,
\begin{equation}\label{eq:fine}
 \Delta_{m,N}=\frac{\phi(0)}{N^{3/2}}
 \left(\sum_{m<n\le N} I_1(z_n)\right)
 \left(1+O_C\left(\frac{1+d_N^2}{N}\right)\right).
\end{equation}
Thus the relative error tends to zero if $d_N=o(\sqrt N)$, in particular
throughout $y\ge N$. For $d_N$ comparable to $\sqrt N$ use \eqref{eq:cubic}.
\end{corollary}
\begin{proof}
Here $h>h_2$ for large $N$, so $\Delta_{m,N}=\sum_{m<n\le N}Q_{n-1}$.
On $y<v<N$ the derivatives of $T(v,y)$ and $F(d_v/\sqrt v)$
differ by $\phi(0)d_v/(2v^{3/2})$. Both vanish for $v<y$. Sum \eqref{eq:increment} over the interval. Below $y$
the geometric tail costs $O_C(N^{-3/2})$ and above it there are at most
$\min(N-m,1+d_N)$ terms, each costing $O_C((1+d_N)N^{-3/2})$,
including the derivative correction. This proves \eqref{eq:cubic}.

For \eqref{eq:fine} keep the exact zero $b_n$ from the proof of
Theorem~\ref{thm:price}. Uniformly for $v\ge0$,
\[
 (g_{n-1}-g_n)(b_n-v)=\frac{\phi(0)v}{n^{3/2}}
 \left(1+O\left(\frac{1+v^2}{n}\right)\right).
\]
Indeed for $x=b_n-v\ge n/2$ differentiate the approximation by $U_n'$.
Use $p_j''=p_j((j-x)^2-j)/x^2$ and, for $i\le n/2$,
$p_{n-i}(x)=\phi(0)n^{-1/2}(1+O((1+i^2+v^2)/n))$
by Stirling for $i+v\le\sqrt n$ and the maximum bound otherwise.
Sum with $\sum c_i=1$ and a geometric tail, then integrate back from
$b_n$. For $x<n/2$ and large $n$ the error alone suffices since
$g_j\le t(\zeta(1+t)-1)\le1$ for $j\ge1$. Fixed small $n$ follow by
smoothness and the same bound.

Integrating gives each term with relative error
$O((1+I_3(z_n)/I_1(z_n))/n)$. This ratio of integrals decreases in $z_n$
by the covariance of $v^2$ and $e^v$ under the normalized $I_1$ weight.
For $D=-\log z_n>1$, splitting at $D$ gives $I_3\ll D^4$ and
$I_1\ge D^2/(2e)$, with $D\le d_N+O(1)$.
Finally $I_1(z_n)/I_1(z_N)\le e^{-(z_n-z_N)}$.
For $N-n\ge d_N+C_0$ with $C_0$ large enough,
$z_n-z_N\ge z_n/2\gg e^{N-n-d_N}$ since $b_n=n+O(1)$.
Thus ranks below $N/2$ are negligible even relatively, and the weighted
mean of $N-n$ is $O(1+d_N)$. Replacing $n^{-3/2}$ by $N^{-3/2}$
now proves \eqref{eq:fine}.

Finally, for a unit exponential $X$,
$I_1(z)=\tfrac12\mathbb E(\log X-\log z)_+^2$ by integration.
From \eqref{eq:regular},
$E_z(0,1)=\sum_{i\ge2}(1-1/i)\Lambda_i(1)$.
For $d_N\to\infty$ with $d_N=o(\sqrt N)$ and $n>y$ we have $-\log z_n=n-y-E_z(0,1)+O(1/n)$.
Since $\mathbb E\log X=-\gamma$, $\log X$ has finite variance and
$(u_+^2)'$ is Lipschitz, centering and the midpoint rule give
\[
 2I_1(z_n)=(n-y-\beta_0-1/2)_+^2+O(1)
 =\int_{n-1}^n \widetilde d_v^2\dd v+O(1).
\]
Below $y$ the sum of $I_1(z_n)$ is bounded by the exponential tail
and $\widetilde d_v=0$ since $\beta_0>0$.
The total error is $O(\min(N-m,d_N))$ against a main term of order
$d_N^2\min(N-m,d_N)$. This proves the shifted cubic law.

\end{proof}

\section{Rates for crossings and translated sums}\label{sec:quant}
We now estimate $h_k-h_\infty$ and the crossing $\tau_k$ of $H_k$ with
$H_1$. Recall that $\sigma_j$ compares neighbours. Put
\[
 L=\log2,\qquad d=\frac14\prod_{p>2}\frac{(1-1/p)^2}{1-2/p}.
\]
Lichtman \cite[Lemma~4 and end of \S2]{Lic} discusses the two sequences of crossings, for Dirichlet series and for translated sums. Laib \cite[Theorem~2 and p.~485]{Lai} gives the translated crossing for all $k>1$ and asks about its decrease and rate of convergence.

Remove the pole due to the prime two in \eqref{eq:regular} by writing
\begin{equation}\label{eq:oddregular}
 e^{U(t,z)}=(1-z/2^{1+t})E(t,z)
 =\big(t\zeta(1+t)(1-2^{-1-t})\big)^z\prod_{p>2}\frac{(1-p^{-1-t})^z}{1-zp^{-1-t}}.
\end{equation}
Use logarithms real at $(0,2)$, where $e^{U(0,2)}=d$.
The odd logarithms converge normally near $t=0$ on each closed
$z$-disc of radius less than three. With all derivatives taken at $(0,2)$ set
\[
 u=U_z,\qquad v=U_t,\qquad
 A=\frac{\pi^2}6+U_{zz}+\frac{U_{zt}}{L},\qquad
 s_k=\log(kL)+\gamma+u ,
\]
where $\gamma$ is Euler's constant. In this section put $X_k=k/2-s_k$, $y=(v-h)/L$, $E_k=\log^3(k+1)/k^2$ and set
\begin{align}
 D_k(h)&=X_k^2+\frac{5k}{4}+A-y\left(X_k+\frac12\right)\notag\\
 &\qquad-\frac1k\left(2(s_k+y/2)^2+s_k+2A+\frac{U_{tt}}{2L^2}\right).
 \label{eq:D}
\end{align}

\begin{theorem}\label{thm:roots}
For every $k\ge2$, $H_k(\tau_k)=H_1(\tau_k)$ has exactly one solution $\tau_k>1$. These exponents decrease strictly, and
\[
             \tau_k-1\sim\sqrt{\frac{2d}{L}}\,
                             \frac{2^{-k/2}}{\sqrt k}.
\]
Uniformly for $0\le h\le B$ with $B$ fixed,
\begin{align}
 1-f_k(h)&=dL\,2^{-k}\big(D_k(h)+O_B(E_k)\big),\label{eq:deficit}\\
 f_k(0)-f_k(h)&=hd\,2^{-k}\left(X_k+\frac12+
       \frac{2s_k+(v-h/2)/L}{k}+O_B(E_k)\right).\label{eq:shift}
\end{align}
For the unique roots $f_k(h_k)=f_1(h_k)$ and $f_1(h_\infty)=1$,
\begin{equation}\label{eq:cross}
 -f'_1(h_\infty)(h_k-h_\infty)
   =dL\,2^{-k}\big(D_k(h_\infty)+O(E_k)\big).
\end{equation}
In particular the deviations have successive ratio tending to $1/2$.
\end{theorem}

The first three orders of \eqref{eq:D} are
\[
 \frac{k^2}4-k\log k+
 \left(\frac54-\log L-\gamma-u+\frac{h-v}{2L}\right)k+O_B(\log^2(k+1)).
\]
Translation first enters at the linear order. Differentiating \eqref{eq:oddregular} gives
\[
 u=-\frac12-\sum_{m\ge2}\frac{\Lambda_m(1)}m+
   \frac12\sum_{p>2}\frac{(2/p)^2}{1-2/p},\qquad
 \frac v2=\gamma+L-\sum_{p>2}\frac{\log p}{(p-1)(p-2)}.
\]
The coefficient $dv/2$ also occurs in the expansion for odd integers in \cite[(4)--(5)]{Pad}.

\begin{proof}
The product $H_k/H_1=R_1\cdots R_{k-1}$ decreases strictly from infinity to zero. At its crossing the next ratio $R_k$ is strictly less than one by strict log-concavity. This proves uniqueness and strict ordering.

For $s=1+t$ put $B(t)=2^{1+t}$ and $Z(s)=\prod_{p>2}(1-(2/p)^s)^{-1}$.
Let $M_t$ be the sum of independent geometric variables of ratios $(2/p)^s$
over odd primes. Separating powers of two and using \eqref{eq:oddregular} gives
\[
 H_k(s)=2^{-ks}Z(s)\Pr(M_t\le k),\qquad W(t)=t^2Z(1+t)/d,
\]
\[
 \log W(t)=U(t,B(t))-U(0,2)-(B(t)-2)\log t=O(t(1+|\log t|))
 \quad(t\downarrow0).
\]
At $s=1+c\,2^{-k/2}k^{-1/2}$ with $c>0$ fixed we have
$\Lambda_1(s)\sim k(\log2)/2$. The mean and variance of $M_t$ both equal $2^s\Lambda_1(s)+O(1)\sim k\log2$, so $\Pr(M_t\le k)\to1$. Hence $H_k/H_1\to2d/(c^2\log2)$. Bracketing the crossing proves its asymptotic.

We finish using Theorem~\ref{thm:uniform} below. Its proof uses only the Euler product and the coefficient identity above. Let $F(K)=D_K(0)$ with real rank $K$. Direct differentiation gives
\begin{align*}
 F'(k)&=X_k+\frac14-\frac v{2L}+\frac{2s_k+v/L}{k}
                +O(\log^2(k+1)/k^2),\\
 F''(k)&=\frac12-\frac1k+O(\log(k+1)/k^2),\qquad F'''(k)=O(k^{-2}).
\end{align*}
For bounded $q=h/L$, Taylor expansion of $F(k+q)$ with the quadratic correction in \eqref{eq:uniform} gives $D_k(h)+O_B(qE_k)$. In the proof of that theorem, differentiating the remainder once with respect to a bounded real $h$ preserves the $O_B(E_k)$ estimate. Indeed the differentiated contour estimates retain their geometric factor, with $-t$ multiplying $A$ before subtraction of its first two coefficients. In the error integral from \eqref{eq:diag} the extra factor $t$ even saves a factor $1/\lambda$ by the same scaling. This proves \eqref{eq:deficit} and, by integration from zero to $h$, \eqref{eq:shift} with its factor $h$.

Finally Theorem~\ref{thm:all} and \eqref{eq:deficit} give $h_k-h_\infty=O(k^2 2^{-k})$ since $f'_1(h_\infty)<0$. Taylor expansion of $f_1$ and replacement of $h_k$ by $h_\infty$ in $D_k$ cost $O(k^4 4^{-k})$ in total, absorbed by the error in \eqref{eq:cross}.
\end{proof}

\begin{corollary}[Translations of order $k$]\label{cor:growing}
For each fixed integer $m\ge2$, uniformly on $0\le h\le Bk$ with $B$ fixed,
\[
 (-1)^m f_k^{(m)}(h)
 =\frac{d\,2^{-k}\Gamma(m-1)}{(kL+h)^{m-1}}
   \left(1+O_{B,m}\left(\frac{\log(k+1)}k\right)\right).
\]
In particular, on the same interval,
\begin{align*}
 f_k(h)-f_k(0)-hf'_k(0)
 &=d\,2^{-k}\left((kL+h)\log\left(1+\frac{h}{kL}\right)-h\right)\\
 &\qquad\times\left(1+O_B\left(\frac{\log(k+1)}k\right)\right).
\end{align*}
\end{corollary}
\begin{proof}
Put $\lambda=kL+h$. From the separation of powers of two above,
\[
 (-1)^mf_k^{(m)}(h)=2^{-k}\int_0^\infty
 t^{m-2} e^{-\lambda t}\,t^2Z(1+t)\Pr(M_t\le k)\dd t .
\]
For $0<t\le1$ the product estimate gives
$t^2Z(1+t)=d+O(t(1+|\log t|))$. Also $\mathbb E M_t\ll 1+|\log t|$. By Markov's inequality the cost of replacing $t^2Z\Pr(M_t\le k)$ by $d$ is bounded pointwise by $O((t+1/k)(1+|\log t|))$. Integrate with $x=\lambda t$, using $\lambda\asymp_B k$. For $t\ge1$ use $Z(1+t)\le Z(2)$, giving an exponentially small tail. This proves the first formula. Integrate the case $m=2$ against the nonnegative weight $h-r$ at shifts $0\le r\le h$ to get the second.
\end{proof}

\subsection{The complete deficit for moving translations}

The normalized deficit has an especially simple dependence on $h$ if the rank is allowed to be real in the approximation. For real $K>0$, $D_K(0)$ denotes the expression in \eqref{eq:D} at zero translation with $k$ replaced throughout by $K$.

\begin{theorem}[Uniform translation]\label{thm:uniform}
For $k\ge2$ and $h\ge0$ put $q=h/L$, $K=k+q$, $\lambda=KL$.
With $Y=15+\log\lambda$ and $\mu=\lambda-1/5$ define
\[
 E(\lambda)=\min\left\{
 \frac{140Y^3}{\lambda^2},\
 \frac{6.6Y^3}{\lambda^2}+
 \frac{6\cdot10^5}{\mu^2}(1+\mu/32)e^{-\mu/32}\right\}.
\]
Then
\begin{align}
 \frac{2^k(1-f_k(h))}{dL}
 &= D_K(0)+\left(\frac14+\frac{v}{2L}\right)q-\frac{q^2}{4}+\mathcal R,\label{eq:uniform}\\
 |\mathcal R|&\le
 E(\lambda)
       +2\cdot10^{10}(1+h)^2(4/5)^k .\label{eq:effective}
\end{align}
In particular $|\mathcal R|<0.96$ for $k\ge360$ and $0\le h\le k^2$.
The error is $O_B(\log^3(k+1)/k^2)$ uniformly for $0\le h\le Bk$.
More generally it is $O_B((1+\log\lambda)^3/\lambda^2)$ for $0\le h\le k^B$.
\end{theorem}

For $q=\alpha k$ with $\alpha$ in a compact subset of $[0,\infty)$ the first terms are
\[
 \frac{1+2\alpha}{4}k^2-(1+\alpha)k\log k+
 \left(\frac54+\frac{3\alpha}2-\frac{v}{2L}
 -(1+\alpha)(\log((1+\alpha)L)+\gamma+u)\right)\!k
 +O(\log^2(k+1)).
\]
In particular a direct substitution of $h=\alpha kL$ into the truncated expansion for bounded shifts would miss part of the linear coefficient.

The proof in Appendix~\ref{app:fp} separates the coefficient at the
prime two from the regular part. Its integral depends on $k,h$ only
through $\lambda$. The residue at the second pole supplies exactly
the quadratic correction in \eqref{eq:uniform}.

\subsection{The transition for derivatives}

Let $m\ge2$ be a fixed integer, $\lambda=kL+h$, $\rho=2\log\lambda$, and write
\[
 V_{k,m}=\frac{2^k\lambda^{m-1}(-1)^m f_k^{(m)}(h)}{d\Gamma(m-1)},
 \quad p_\rho(j)=e^{-\rho}\rho^j/j!,\quad
 G_m(z)=e^{U(0,2z)-U(0,2)}\frac{\Gamma(m+1-2z)}{\Gamma(m-1)} .
\]
Let $\Phi,\phi$ be the standard normal distribution function and density,
$\psi=\Gamma'/\Gamma$, and $\mathcal H_j=(-1)^j\phi^{(j)}/\phi$ the
probabilists' Hermite polynomials. Set
\[
 G=G_m,\quad g_i=[z^i]G,\quad
 d_1=G'(1)=2u-2\psi(m-1),\quad
 d_2=G''(1)=d_1^2+4U_{zz}+4\psi'(m-1).
\]
The absolute expansion below uses the finite differences of the Poisson
law familiar from mod-discrete expansions \cite{BKN}. For a relative
estimate in the far left tail we instead control products of successive
conditional probabilities.

\begin{theorem}[Poisson corrections and small probabilities]\label{thm:poisson}
Write $C_j=\sum_{i=0}^j p_\rho(i)$ with $C_j=0$ for $j<0$,
$a_j=C_{j-1}/C_j$ for $j\ge0$, $a_j=0$ for $j<0$, and $a=a_k$.
As $k\to\infty$, uniformly for $h\ge0$,
\begin{equation}\label{eq:relative}
 \frac{V_{k,m}}{C_k}
 =G(a)+\sum_{i\ge2}g_i a^{i-1}
       \sum_{\ell=1}^{i-1}(a_{k-\ell}-a)+O_m(\rho^{-2}).
\end{equation}
The correction is $O_m(\rho^{-1})$. The error is relative even when
$C_k$ is arbitrarily small. The corresponding absolute expansion is
\begin{equation}\label{eq:poiscorr}
 V_{k,m}=C_k-d_1 p_\rho(k)
      +\frac{d_2}{2}\big(p_\rho(k)-p_\rho(k-1)\big)+O_m(\rho^{-3/2}).
\end{equation}
For $x=(k-\rho)/\sqrt{\rho}$ in any fixed bounded interval put
\begin{align*}
 A_m(x)&=\tfrac12-\mathcal H_2(x)/6-d_1,\\
 B_m(x)&=-x/12+\mathcal H_3(x)/24-\mathcal H_5(x)/72
             -d_1\mathcal H_3(x)/6-d_2 x/2 .
\end{align*}
Then
\[
 V_{k,m}=\Phi(x)+\phi(x)\left(\frac{A_m(x)}{\sqrt\rho}
                +\frac{B_m(x)}{\rho}\right)+O_m(\rho^{-3/2}).
\]
If $k=\lfloor y\rfloor$ and $x$ is instead computed with the real
threshold $y$, put $\beta=\{y\}$ locally. Replace $A_m$ by $A_m-\beta$ and
$B_m$ by $B_m+\beta(x A_m-A_m')-x\beta^2/2$.
For $b=k/\rho\le1-\epsilon$ with any fixed $0<\epsilon<1$ put
$J_m(z)=G(z)/(1-z)$. Then
\begin{equation}\label{eq:smallprob}
 V_{k,m}=p_\rho(k)\left(J_m(b)-\frac{b}{2\rho}J_m''(b)
                      +O_{m,\epsilon}(\rho^{-2})\right).
\end{equation}

These formulas also hold for variable $m\ge2$ with the replacements
\[
 r=m-1,\qquad w=\lambda/r,\qquad
 \rho\mapsto\eta=2\log w,\qquad
 G\mapsto\widehat G(z)=r^{2(z-1)}G_m(z)
\]
throughout, recomputing the Poisson probabilities, ratios and derivatives.
In particular $\widehat d_1=d_1+2\log r$ and
$\widehat d_2=\widehat d_1^2+4U_{zz}+4\psi'(r)$.
As $w\to\infty$ the implied constants are independent of $m$.
This includes all $h\ge0$ if $m=o(k)$.

In the original variables let $Q$ denote the correction sum in
\eqref{eq:relative} and $R=V_{k,m}/C_k-G_m(a)-Q$.
For all $k,m\ge2$ and $h\ge0$ we have
\[
 \frac{|Q|}{G_m(a)}\ll \frac{a r^{4a}(1+\log r)^2}{\rho},\qquad
 \frac{|R|}{G_m(a)}\ll \frac{r^{4a}(1+\log r)^4}{\rho^2}
\]
with absolute constants.
\end{theorem}
For the proof in Appendix~\ref{app:poisson}, the change of scale
amounts to dividing a gamma variable by its mean. A single analytic
estimate then gives both the absolute and the relative formulas.
The variance of a truncated Poisson variable controls the ratios $a_j$.
The appendix also shows why the original scale
cannot give a vanishing uniform error for all linear orders.

\appendix
\section{The increasing tail and finite comparisons}\label{app:init}
\begin{proof}[Proof of Lemma~\ref{lem:initial}]
Write $s=1+t$, $P(t)=\Lambda_1(s)$, $H_j=H_j(s)$, $L=\log2$,
$B=2^s$, $L_i=\sum_p(\log p)p^{-is}$ and $C=1/t+P'(t)$.

\paragraph{Elementary bounds.}
For $0<t\le1$,
\[
 C=\frac1t+\frac{\zeta'(s)}{\zeta(s)}+\sum_{i\ge2}L_i
 \le\frac7{12}+\sum_{i\ge2}L_i,\qquad BC<4L.
\]
Indeed for $Y$ gamma of shape $s+1$ and rate one, Mellin integration gives
$u=\zeta(s)-1/t=1/2+s\mathbb E W(Y)$ with
$W(v)=(\frac12\coth(v/2)-1/v)/v$.
The function $W$ decreases from $1/12$ to zero by
$v^2+v\sinh v\ge4(\cosh v-1)$, term by term. Adding a gamma increment
gives $u'\le1/12$, so $(u+tu')/(1+tu)\le7/12$.
After multiplication by $B$ the upper bound for $C$ is convex in $t$.
At $t=0,1$ it is less than $4L$ by keeping $2,3,5,7$ and using
\[
 \sum_{p>7}\frac{\log p}{(p-1)^2}\le
 \frac16\sum_{b=7,9}\left(\frac{\log(b+1)}b+\log(1+1/b)\right)<\frac17 .
\]
Here average the convex function $\log(v+1)/v^2$ over intervals
of length six centred at $p-1$ for $p=11+6j,13+6j$, $j\ge0$.
At $t=1$ the tail of $\sum_{i\ge2}L_i$ gains another factor $11^{-2}$.

\paragraph{The odd part.}
For $k\ge16$ integrate $(tH_{k+1})'$ on $(0,1)$, using
$-H'_{k+1}=\sum_{i=1}^{k+1}L_iH_{k+1-i}$. The boundary term
$H_{k+1}(2)\ge H_k(2)/4$ exceeds $\int_1^\infty H_k(1+t)\dd t
\le H_k(2)/(kL)$. Hence
\[
 f_{k+1}(0)-f_k(0)>
 \int_0^1t\left(\sum_{i=2}^{k+1}L_i H_{k+1-i}-C H_k\right)\dd t.
\]
For odd primes set $q_p=(2/p)^s$, $Z=\prod_{p>2}(1-q_p)^{-1}$ and
let $M$ sum independent geometric variables of ratios $q_p$.
Then $H_j=B^{-j}Z\Pr(M\le j)$. Multiplying the parentheses by
$B^{k+1}/(LZ)$ gives
\[
 S=\sum_{\ell=0}^k\Pr(M=k-\ell)
 \left(\ell-BC/L+\sum_{p>2}\frac{\log p}L\sum_{i=2}^{\ell+1}q_p^i\right).
\]
The term $\ell$ counts powers of two. Put $x=-\log t$, $y=\sum q_p=BP-1$.
For $t\le1/16$ we have $x-1<P\le x$, since
$P=x-b+\int_0^t C(v)\dd v$ with $b=\sum_{i\ge2}\Lambda_i(1)/i\in(1/4,1/2)$
and $\int_0^t C=\log(t\zeta(1+t))+
 \sum_{i\ge2}(\Lambda_i(1)-\Lambda_i(s))/i>0$.
For $b$ keep $2,3,5$ below and sum $1/(2n(n-1))$ above.
Thus $y\le2x-2/3$ since $B-2\le3t/2$.
Also $\mathbb EM-y\le\sum_{p>2}4/(p(p-2))<2$ by summing over odd integers
and omitting nine. For $1/16\le t\le1$ monotonicity now gives
$S\ge k-4-\mathbb EM>0$.

For $t\le1/16$ and $\ell\ge2$ the prime three contributes more than one,
since $q_3>0.63$. Thus, writing $P_j=\Pr(M=j)$, we get
\[
 S\ge\mathbb E(k-3-M)_+-4P_k-3P_{k-1}-P_{k-2}.
\]
Each rank costs at most one unit of $y$. Indeed the generating function
is $\exp(\sum_{i\ge1}\lambda_i(z^i-1))$ with
$\lambda_i=\sum_{p>2}q_p^i/i$. Differentiate the cumulative probability
(the series and its derivative converge locally uniformly) to obtain
\[
 -\frac{d}{dy}\Pr(M\le j)
 =\sum_{i\ge1}\lambda_i'(y)\Pr(j-i<M\le j)\ge P_j,
\]
since $\lambda_1=y$ and every $\lambda_i$ increases.

Write $d=\lim_{t\downarrow0}t^2Z$ and $U=t^2Z/d$.
Since $\log Z=y+\sum_{i\ge2}\lambda_i$,
\[
 0\le\log U\le (3x/2+3)t .
\]
Indeed $\log U=(B-2)P+2\int_0^t C+\sum_{i\ge2}(\lambda_i(t)-\lambda_i(0))$
where the last sum is between $-2t$ and zero by
$\sum_{p>2}4\log(p/2)/(p(p-2))<2$ (use the same prime tail bound).
Here $\lambda_i(t)$ denotes evaluation at the indicated $t$.
Use $B-2\ge2Lt$ and $x\ge\log16$ for the lower bound.
In the integral it remains to average $S$ against $Ue^{-(k+1)Lt}\dd x$,
up to the positive factor $dL2^{-k-1}$.
Since $dy/dx=B(1-t(C+LP))>3/2$ and
$Ue^{-(k+1)Lt}\le\exp((3x/2-8)e^{-x})<21/20$,
the negative terms cost at most $8(21/20)(2/3)=28/5$.
For the positive term keep $x=\log k+v$, $0\le v\le3$.
Then $k-3-\mathbb EM\ge k-13/3-2\log k-2v\ge6-2v$.
Its contribution is at least
$\int_0^3(6-2v)(1-3e^{-v}/4)\dd v=6-3e^{-3}/2>28/5$.

\paragraph{The five arguments.}
For each required $j,c$ write $F(t)=e^{-ct}H_j(1+t)$.
Periodizing $e^{x-b e^x}$ with period $L$ gives
\begin{equation}\label{eq:quad}
 \left|L\sum_{a\in\mathbb Z}2^a F(2^a)-f_j(c)\right|
 \le f_j(c)/90000.
\end{equation}
Indeed for one exponential $e^{-bt}$, $b>0$, the Fourier coefficients
times $L$ are $b^{-1+im\xi}\Gamma(1-im\xi)$, $\xi=2\pi/L$.
By reflection the relative error is at most
$2\sum_{m\ge1}(\pi m\xi/\sinh(\pi m\xi))^{1/2}<1/90000$
using $\pi\xi>28.47$ and a ratio below $10^{-4}$. Sum by positivity.

Keep $-21\le a\le3$. The omitted upper sum before multiplication by $L$
is below $10^{-8}$ by $H_j\le(2^{-s}(1+2/t))^j$ and geometric summation
($c\ge3/4$ if $j=1$). The lower sum differs by at most $8\delta$ from
\[
 [z^j]\frac{\delta^{1-z}E(0,z)}{1-2^{z-1}},\qquad \delta=2^{-22}.
\]
Indeed on $|z|=1$ the change in the logarithm of the generating function
from $t^{-z}E(0,z)$ to $e^{-ct}t^{-z}E(t,z)$ is at most
$t(1+2L+\sum_{i\ge2}L_i(0))<7t/2$.
The original modulus is at most $1/t$ by positivity of the coefficients
of its logarithm and $E(0,1)=1$. Thus each coefficient changes by at
most four, giving the bound by summing $4t$.

For clarity we give details of the finite arithmetic. Use
\[
 \Lambda_i(s)=\sum_{r\le24/i}\frac{\mu(r)}r\log\zeta(irs)+\theta_i,
 \qquad |\theta_i|\le2^{-24},\quad 1\le i\le16.
\]
At $s=i=1$ omit $r=1$ to get $-b$. The tail after M\"obius inversion
is bounded by $\frac12\sum_{v\ge25}(1+2/(v-1))2^{-v}$.
For $w>1$ and $a=16$ use
\[
 \zeta(w)=\sum_{n\le a}n^{-w}
 +a^{-w}\max\left(0,\frac a{w-1}-\frac12+
 \frac w{12a}-\theta\,\frac{w(w+1)(w+2)}{720a^3}\right),\quad 0\le\theta\le1 .
\]
This follows by integrating $e^{-av}(1/v-1/2+vW(v))$ against
$v^{w-1}\dd v/\Gamma(w)$ and using $1/12-v^2/720\le W(v)\le1/12$
by the power series after clearing $\sinh(v/2)$.
Use positive bounds in $jH_j=\sum_{i=1}^j\Lambda_i H_{j-i}$,
truncating negative lower bounds at zero. For the lower tail take
$\Lambda_1=22L-b$, $\Lambda_i=\Lambda_i(1)$ for $i>1$, then divide
the series times $\delta$ by $1-e^{Lz}/2$.

In units of $10^{-6}$ this gives
\[
\begin{array}{c|rrrr}
 j&1&2&3&4\\ \hline
 \min(f_j,f_{j+2})(c_j)-f_{j+1}(c_j)>&4800&7000&4200&2500
\end{array}
\]
and $f_1(3/4)>1.02$, $f_3(1)-f_1(1)>0.004$ in ordinary units.
At zero each value of $10^6 f_j$ differs from the entry below by less than $20$:
\[
\begin{array}{c|rrrrrrr}
 j&3&4&5&6&7&8&9\\ \hline
 &1030835&997342&988882&988754&991021&993537&995621\\
 j&10&11&12&13&14&15&16\\ \hline
 &997150&998199&998888&999326&999598&999763&999862
\end{array}
\]
To reproduce the bounds, use $bT(2)+T(v)$ for the lower logarithm of
$2^b v$, $b\ge0$, $1\le v<2$, and add $(b+1)10^{-12}$ for the upper,
where $T(v)=2\sum_{j=0}^{11}((v-1)/(v+1))^{2j+1}/(2j+1)$.
The error follows by geometric summation. To bound $e^{-u}$, $0\le u\le64$,
raise the Taylor bounds of degrees 13 and 14 for $e^{-u/64}$ to power 64.
Compute $n^{-1-t}$ first, then take powers through 24.
These rational bounds suffice for every strict comparison above.
The limit at zero shift follows from Lemma~\ref{lem:ratio}.
\end{proof}

\paragraph{Equality for the prescribed test in Section~\ref{sec:price}.}
Suppose $h=h_N$ and $N\ge3$, so $3/4<h<1$.
Write $u_i=a_{i1}/a_{ii}$ and $v_i=a_{iN}/a_{ii}$.
Only these two columns attain the maximal mean payoff.
It suffices to decrease both by moving a small mass between rows.
We use $u_2>5/6$, $u_3<5/9$ and the strict bounds
\[
\begin{array}{c|ccccc}
 N&3&4&5&6&\ge7\\ \hline
 v_1<&.50&.30&.15&-&-\\
 v_2>&.80&.60&.36&.21&-\\
 v_3<&-&-&.70&.471&1/3
\end{array}
\]
For $3\le N\le5$ move mass from row two to
$(5\mathbf e_1+3\mathbf e_3)/8$, using $v_3\le1$ for $N\le4$ and $v_3<.70$ for $N=5$.
For $N\ge6$ move it from $(2\mathbf e_2+\mathbf e_N)/3$ to row three.
The weights follow from $(1-5/6)/(1-5/9)=3/8$ and $(5/9)/(5/6)=2/3$.

Here are details to verify the bounds with the same prime sums.
Put $t_i=\sigma_i-1$. Substitution into $H_i-H_{i+1}$ gives opposite
signs, negative first, at the ends of the respective intervals
\[
 (.14,.141),\quad(.0537,.054),\quad(.0207,.0209)
\]
for $t_1,t_2,t_3$. A quotient of integrals on $[a,b]$ is a weighted
average of the pointwise ratio. For a smaller numerator rank it
increases with either endpoint and decreases with $h$, by
Theorem~\ref{thm:primitive} and covariance. For a larger rank reverse
these directions. Thus the following triples $(a,b,h)$ suffice:
\[
\begin{array}{c|ccc}
 &a&b&h\\ \hline
 u_2&.0537&.14&1\\
 u_3&.0209&.054&3/4\\
 v_1&.14&.4&1\\
 v_2&.054&.141&3/4\\
 v_3&.0207&.0537&1
\end{array}
\]
For $N=3$ row three extends to zero, which only lowers $u_3$.
For $N\ge7$ first use $H_N\le H_7$ on row three.
With midpoint $a_0$ and half-length $b_0$ bound the average of each
$F$ from below by its mean at $a_0\pm4b_0/7$ and from above by
$(F(a)+4F(a_0)+F(b))/6$. Indeed
$\cosh(4v/7)\le\sinh(v)/v\le(2+\cosh v)/3$ termwise.
Apply this to each exponential and divide opposite bounds.

\section{Proof of the uniform translation formula}\label{app:fp}
\begin{proof}
Our coefficient extraction keeps the factor $e^{-ht}$ on the positive real axis. Write $\operatorname{FP}$ for the constant Laurent coefficient at $r=0$ and put
\[
 J(\lambda)=\operatorname{FP}\int_0^\infty t^r e^{-\lambda t} Z(1+t)\dd t,
 \qquad B(t)=2e^{Lt}.
\]
The continuation defining this integral is given below. We first prove
\begin{align}
 \frac{2^k(1-f_k(h))}{dL}
 &= P(k,h)-\frac{J(\lambda)}{dL}+\mathcal E,\label{eq:fp}\\
 P(k,h)&=(u-k/2)^2+\frac k4+U_{zz}+\frac{U_{zt}}{L}
      +\frac{v-h}{L}\left(u-\frac{k+1}{2}\right),\notag\\
 |\mathcal E|&\le 2\cdot10^{10}(1+h)^2(4/5)^k.\notag
\end{align}
Let $R=5/2$, $\delta=1/32$, and denote the integral
$(2\pi i)^{-1}\int_{|z|=R} F(z)z^{-k-1}\dd z$ by $C_k(F)$.
For $0<t<\delta$ put
\[
 A(t,z)=\frac{e^{U(t,z)-ht}}{1-z/B(t)},\qquad A_j(z)=[t^j]A(t,z).
\]
Move the coefficient circle out past the pole at $B(t)$. This gives
\[
 e^{-ht}H_k(1+t)=2^{-k}e^{-\lambda t} Z(1+t)+ C_k(t^{-z}A(t,z)).
\]
Insert $t^r$ and integrate first with $\rpart r>R-1$. For the last term subtract
$A_0+tA_1$ inside the contour. The integral with the subtracted remainder is regular at $r=0$. Each of the two removed terms continues near zero as
\[
 C_k\left(A_j(z)\frac{\delta^{z_j-z}}{z_j-z}\right)
   +A_j(z_j)z_j^{-k-1},\qquad z_j=r+j+1.
\]
Indeed the initial contour integral is the sum of residues at zero and two.
For small nonzero $r$ the contour encloses also $z_j$, whose residue has negative sign. This explains the plus sign in the continuation.

The $j=0$ extra term tends to one. For $j=1$ the extra term times $2^k$ is, with $w=1+r/2$,
\[
 -e^{U(0,2+r)}
 \left(\frac{(U_t(0,2+r)-h)w^{-k-1}}r
                 +\frac{2L w^{-k}}{r^2}\right).
\]
Its finite part is $-dL P(k,h)$. The integral of the original coefficient is regular at zero since $H_k(1+t)\ll_k (1+|\log t|)^k$ there.

Here are bounds for all discarded integrals in \eqref{eq:fp}. On $|t|\le1/8$, $|z|=R$ we have $|U(t,z)|<14$ and $|1-z/B(t)|>1/8$.
Indeed
\[
 |t\zeta(1+t)-1|\le |t|(1+|1+t|/(1+\rpart t))\le 2/7
\]
by integrating the fractional part in the sum for $\zeta$. The first two logarithms of \eqref{eq:oddregular}, multiplied by $z$, cost less than $3$ in total. The factor at three costs less than $5$ by $R3^{-7/8}<0.96$. The remaining logarithms cost at most
\[
 \frac{R^2+R}{2(1-R5^{-7/8})}\int_4^\infty x^{-7/4}\dd x<6.
\]
Consequently $|A(t,z)e^{ht}|\le M=10^7$. Cauchy's bound followed by the real Taylor estimate for $e^{-ht}$ gives
\[
 |A_0|\le M,\quad |A_1|\le M(8+h),\quad
 |A-A_0-tA_1|\le M(128+8h+h^2/2)t^2\quad(0<t<\delta).
\]
Thus the three contour terms before normalization cost at most
\[
 R^{-k}M\left(\frac{\delta^{1-R}}{R-1}
 +(8+h)\frac{\delta^{2-R}}{R-2}
 +(128+8h+h^2/2)\frac{\delta^{3-R}}{3-R}\right)
 \le 260 M(1+h)^2R^{-k}.
\]
For $t\ge\delta$ the difference between $e^{-ht}H_k(1+t)$ and the term containing $Z$ is bounded in absolute value by
\[
 R^{-k}e^{-\lambda t}\prod_{p>2}(1-(R/2)(2/p)^{1+\delta})^{-1}.
\]
This follows by weighting the discarded odd levels $j>k$ by $(R/2)^j$. The logarithm of the product is at most
\[
 R2^\delta\log(1+1/\delta)+\frac{R^2}{2(1-R/3)}
                        \int_2^\infty x^{-2}\dd x<\log(10^8).
\]
Now $\lambda>1$, $d\ge1/4$ and $1/(dL)<6$, proving \eqref{eq:fp}.

To compute $J$ set $V(t)=U(t,B(t))$, $a=V'(0)=v+2Lu$ and
$c=V''(0)/2=U_{tt}/2+2LU_{zt}+2L^2U_{zz}+L^2u$. Put
\[
 W(t)=\frac{t^2 Z(1+t)}d,\qquad P_1=a-2L\log t,\qquad P_2=c-L^2\log t .
\]
We record the elementary bound valid for every $t>0$
\begin{equation}\label{eq:diag}
 |W(t)-1-tP_1-t^2(P_2+P_1^2/2)|
 \le 2\cdot10^5 t^3(1+|\log t|/13)^3.
\end{equation}
For $|t|\le1/4$ the above bound for $t\zeta(1+t)-1$ becomes $2/3$. In the odd factors now $|B(t)p^{-1-t}|\le(2/p)^{3/4}$. Hence
\[
 |V(t)|\le 2.4(\log3+1)+
 \frac{2^{3/2}+2.4}{2(1-(2/3)^{3/4})}\int_2^\infty x^{-3/2}\dd x<21 .
\]
Also $|a|\le5$ since $-\log2\le u\le-\log2+\sum_{j\ge3}2/(j(j-2))$ and
$\sum_{j\ge1}\log(j+2)/(j(j+1))\le\log3+1$ by summation by parts in the formula for $v$.
Cauchy's bound gives $|c|\le336$. For $0<t\le\delta$ put $l=|\log t|$.
The identity $\log W=V(t)-V(0)-(B(t)-2)\log t$ gives
\[
 |\log W-tP_1-t^2P_2|\le(1600+l)t^3,\qquad
 |\log W|\le t(18+2l)<1.
\]
Here the third and higher terms of $V$ cost at most $21\cdot4^3t^3/(1-4\delta)$.
Expanding the exponential bounds the left side of \eqref{eq:diag} divided by $t^3$ by
\[
 1600+l+(386+l)(23+3.5l)/2+(18+2l)^3/2\le10^4(1+l/13)^3 .
\]
For $t\ge\delta$ use the decrease of $Z$ to obtain $W(t)\le 3072t^2$ from $W(\delta)<e$. Together with $1/t\le32$, $|P_1|\le5+1.5l$ and $|P_2|\le336+l/2$, this proves \eqref{eq:diag} there as well.

Every removed term now integrates by differentiating
$\Gamma(r+j-1)\lambda^{1-r-j}$, $j=0,1,2$.
Writing $T=\log\lambda+\gamma$ yields
\begin{align*}
 \frac{J(\lambda)}d
 &=\lambda(T-1)-aT-L(T^2+\pi^2/6)\\
 &\quad+\frac{c+L^2 T+(a+2LT)^2/2+L^2\pi^2/3}{\lambda}
 +\mathcal E_1,\qquad
 |\mathcal E_1|\le\frac{2\cdot10^5}{\lambda^2}
 \left(\frac{15+\log\lambda}{13}\right)^3 .
\end{align*}
Indeed the remaining integral converges at $r=0$. After $x=\lambda t$ apply the triangle inequality in $L^3(xe^{-x}\dd x)$ and
$\int_0^\infty xe^{-x}|\log x|^3\dd x\le6/16+81/(4e^3)<2$.
Here $\log^3 x\le27x^2/(8e^3)$ for $x\ge1$. We can also keep the smaller constant $10^4$ from the proof of
\eqref{eq:diag} on $0<t<\delta$, extending just this positive majorant
to the whole axis in the integral. Its contribution to $|\mathcal E_1|/L$
is at most $6.6Y^3/\lambda^2$, since $10^4/(13^3L)<6.6$.
On $t\ge\delta$ we have $|\log t|\le\log32+t$ and hence
\[
 \frac{2\cdot10^5}{L}(1+|\log t|/13)^3
 \le \frac{2\cdot10^5}{L}(1+\log32/13)^3
          e^{3t/(13+\log32)}
 \le 6\cdot10^5 e^{t/5}.
\]
Integrating $t e^{-\mu t}$ from $\delta$ to infinity gives the second
term of the improved bound. The original bound remains available for
small $\lambda$, giving $|\mathcal E_1|/L\le E(\lambda)$.
Finally $P(k,h)-P(K,0)=q(1/4+v/(2L))-q^2/4$. Substitution at $K$ in \eqref{eq:fp} gives \eqref{eq:uniform} and \eqref{eq:effective}.
For $k\ge360$ we have $\lambda>249$. Both terms in the second choice
of $E$ decrease with $\lambda$. At $249$ they are respectively less
than $0.920$ and $0.037$, using $\log249<5.52$ and
$e^{248.8/32}>2300$ (the positive exponential series through degree
$20$ suffices). The remaining term is at most
$2\cdot10^{10}(1+k^2)^2(4/5)^k$, decreasing and below $10^{-12}$
already at $360$.
\end{proof}

\paragraph{Effective bounds for the roots and the nonlinear term.}
Write $D^*(k,h)$ for the right side of \eqref{eq:uniform} without $\mathcal R$, $R(k,h)$ for the right side of \eqref{eq:effective}, and
$B_i=dL2^{-k}(|D^*(k,i)|+R(k,i))$ for $i=0,1$. For $k\ge3$ one has
\[
 \left|-f'_1(h_\infty)(h_k-h_\infty)-dL2^{-k}D^*(k,h_\infty)\right|
 \le dL2^{-k}R(k,h_\infty)+36B_1^2+8B_1(B_0+B_1).
\]
Indeed Theorem~\ref{thm:all} and Lemma~\ref{lem:initial} give $3/4<h_\infty<h_k<1$.
On $[h_\infty,h_k]$ one has $-f'_1\ge1/6$ from the prime two and $0<f''_1\le2f_1\le2$. Thus $h_k-h_\infty\le6B_1$.
Convexity gives $-f'_k(h)\le(f_k(0)-f_k(h))/h\le4(B_0+B_1)/3$ there. Taylor's estimate for $f_1$ gives the result.

For the derivatives the normalized quantity $V_{k,m}$ of Theorem~\ref{thm:poisson} satisfies for $m,k\ge2$ and all $h\ge0$
\begin{align*}
 |V_{k,m}-1|&\le
 \frac{m-1}{\lambda}(50+6\log\lambda+6(m+1))
  +\frac{3072m(m-1)}{\lambda^2}\\
 &\quad +(4/5)^k
 \left(4\cdot10^5\sqrt\lambda+\frac{4\cdot10^8m(m-1)}{\lambda^2}\right).
\end{align*}
Indeed $|W(t)-1|\le t(50+6|\log t|)+3072t^2$ by the bounds on $\log W$ below $\delta$ and on $W$ above it. For $0<t\le\delta$, weighting odd levels as in \eqref{eq:fp} costs the factor $(4/5)^k$ times a product whose logarithm is at most
\[
 R2^t\log(1+1/t)+75/8
 \le R\log(1/t)+R/e+R2^\delta\delta+75/8 .
\]
Thus $W(t)\Pr(M_t>k)\le (4/5)^k 2\cdot10^5t^{-1/2}$ there, with $M_t$ as in the proof of Theorem~\ref{thm:roots}. Above $\delta$ use $(4/5)^k4\cdot10^8t^2$.
Integrate with $t=x/\lambda$ against $x^{m-2}e^{-x}\dd x/\Gamma(m-1)$ as in Corollary~\ref{cor:growing}, using $|\log x|\le x+1/x$ for the term with factor $x$ and $\Gamma(m-3/2)/\Gamma(m-1)\le\sqrt{\pi}$. For $m=2$, taking the supremum of this bound over $kL\le\lambda\le kL+h$ bounds the relative error in the nonlinear term of Corollary~\ref{cor:growing} for $h>0$, by integration with the nonnegative weight.

\section{Proof of the derivative formulas}\label{app:poisson}
\begin{proof}
Put $\delta=1/32$ and use the law of $M_t$ from the proof of Theorem~\ref{thm:roots} at $s=1+t$. For $t=x/\lambda$ and $W(t)=t^2Z(1+t)/d$ put
\[
 F_\lambda(z)=\int_0^\infty W(t)\,\mathbb E z^{M_t}
                 \frac{x^{m-2}e^{-x}}{\Gamma(m-1)}\dd x,\qquad
 V_{k,m}=[z^k]\frac{F_\lambda(z)}{1-z}.
\]
Inside this coefficient extraction $\lambda$ is held fixed.
The gamma variable $x$ is a sum of $r$ independent exponentials of
mean one. Its average $Y=x/r$ satisfies
$\mathbb E(Y^{-1/5}+Y^8)\le\Gamma(4/5)+8!$ by convexity.
For $|z|\le11/10$ put
\[
 A(t,z)=t^{2z}Z(1+t)\mathbb E z^{M_t}/d,\qquad
 A(0,z)=e^{U(0,2z)-U(0,2)} .
\]
For $0<t\le\delta$, writing $B(t)=2e^{Lt}$ gives
\[
 A(t,z)=\exp\{U(t,B(t)z)-U(0,2)-(B(t)-2)z\log t\}.
\]
Thus $|A(t,z)-A(0,z)|\ll t(1+t^2)(1+|\log t|)$ on the whole
positive axis. Indeed regularity gives the bound near zero. For
$t\ge\delta$ the odd product is bounded by its value at
$(\delta,11/10)$, leaving at most $O(1+t^{11/5})$.

Since $t=Y/w$, for $w\ge1$ this gives
\begin{equation}\label{eq:mod}
 e^{-\eta(z-1)}F_\lambda(z)
 =\mathbb E[Y^{2-2z}A(t,z)]
 =\widehat G(z)+O((1+\log w)/w).
\end{equation}
Indeed $\widehat G(z)=A(0,z)\mathbb E Y^{2-2z}$ and the pointwise
error is bounded by a constant times $(1+Y^8)(1+\log w)/w$.
In particular $\widehat G$ is uniformly bounded on the disc and
bounded below by a positive constant on $[0,1]$.
For the latter use $\Pr(Y\ge1/2)\ge1/8$ by Cauchy--Schwarz
and $\mathbb E Y^2\le2$.

We first prove the formulas with the replacements, writing $\rho,G$
temporarily for $\eta,\widehat G$. Cauchy's bound on $|z|=11/10$
in \eqref{eq:mod} gives $\sum_{i\ge0}(1+i)^4|g_i|\ll1$ and bounds
the sum of absolute error coefficients by $O((1+\rho)e^{-\rho/2})$.
Since $C_{k-i}\le C_k$,
\[
 \frac{V_{k,m}}{C_k}=\sum_{i\ge0}g_i\frac{C_{k-i}}{C_k}
                  +O((1+\rho)e^{-\rho/2}).
\]
For $X\sim\operatorname{Pois}(\rho)$, the mean
$\mathbb E[X\mid X\le j]=\rho a_j$ increases with $j\ge0$.
For $j\ge1$ the second factorial moment is $\rho^2a_ja_{j-1}$, so
\[
 0\le\operatorname{Var}(X\mid X\le j)
 =\rho a_j\big(1-\rho(a_j-a_{j-1})\big).
\]
Thus $0\le a_j-a_{j-1}\le1/\rho$, also true for $j\le0$ by convention.

Write $\Delta_\ell=a_{k-\ell}-a$. For each $i\ge2$ expand
$\prod_{0\le\ell<i}(a+t\Delta_\ell)$ from $t=0$ to $1$.
Every factor is in $[0,a]$ throughout, so the second derivative has
modulus at most $a^{i-2}(\sum_{\ell<i}|\Delta_\ell|)^2$. Hence
\[
 \left|\frac{C_{k-i}}{C_k}-a^i-a^{i-1}
           \sum_{0\le\ell<i}\Delta_\ell\right|
 \le\frac{i^2(i-1)^2}{8\rho^2}\,a^{i-2}.
\]
The product includes a zero factor for $i>k$, so this argument needs
no truncation. Summing proves \eqref{eq:relative}, with the stated
correction size since $|\Delta_\ell|\le\ell/\rho$.
Positivity of $G$ on $[0,1]$ makes the error relative.

For \eqref{eq:poiscorr} expand $G(z)$ through degree two at $1$.
After division by $1-z$ the first three terms are
$1/(1-z)-d_1+d_2(1-z)/2$. The remaining analytic function is
$O(|1-z|^2)$ on the unit circle by the moment bound. Its product with the Poisson
generating function contributes to any coefficient at most a constant times
\[
 \int_{-\pi}^{\pi}|\theta|^2\exp(-2\rho\theta^2/\pi^2)\dd\theta
 =O(\rho^{-3/2}).
\]
The error in \eqref{eq:mod} is already smaller by the preceding
coefficient bound.

For completeness let $s=\rho^{-1/2}$ and $y_j=(j-\rho)s$. On
$|y_j|\le\rho^{1/12}$, Stirling's formula with the $1/(12j)$ term
in the logarithm gives, at $y=y_j$,
\[
 p_\rho(j)=s\phi(y)\left[
 1+\frac{s\mathcal H_3(y)}6+
 s^2\left(\frac{\mathcal H_4(y)}{24}+\frac{\mathcal H_6(y)}{72}\right)
 +O\big(s^3(1+|y|^9)\big)\right].
\]
Indeed the logarithm after removing $s\phi(y)$ has linear coefficient
$\mathcal H_3(y)/6$, quadratic coefficient $-y^4/12+y^2/4-1/12$
and remainder $O(s^3(1+|y|^5))$. The discarded tails are exponentially
small in $\rho^{1/6}$ by the exponential moment at
$\pm\rho^{-5/12}/2$ and the Gaussian bound.
Sum each Gaussian polynomial $F$ to the included endpoint $x$ using
\[
 s\sum_{j\le k} F(y_j)=\int_{-\infty}^x F(t)\dd t+
          sF(x)/2+s^2F'(x)/12+O_F(s^4),
\]
by Euler--Maclaurin with integrable fourth derivative. The extended
sum includes negative indices only in the negligible Gaussian tail.
Using $(\phi\mathcal H_j)'=-\phi\mathcal H_{j+1}$ gives the indicated
$A_m,B_m$ with $d_1=d_2=0$ for $C_k$. Now
$p_\rho(k)-p_\rho(k-1)=-xs p_\rho(k)$, proving the full formula.
Taylor expansion at $x-\beta s$ gives both rounding terms.

Finally extract the coefficient after moving $1/(1-z)$ into $J_m$.
On division by $p_\rho(k)$ the error from \eqref{eq:mod} is still
$O_{\epsilon}((1+\rho)e^{-\rho/2})$, since
$C_k/p_\rho(k)\le 1/(1-b)$. For $i\ge2$, using zero probabilities
at negative indices,
\[
 \left|\frac{p_\rho(k-i)}{p_\rho(k)}
       -b^i+\binom i2 b^{i-1}/\rho\right|
 \le \frac{i^2(i-1)^2}{8\rho^2}\,b^{i-2}.
\]
For $i\le k$ apply the same Taylor argument to
$\prod_{0\le\ell<i}(b-t\ell/\rho)$, bounding each undifferentiated
factor by $b$. For $i>k$ divide by $b^i$ and use
$|1-S|\le S^2/2$ for $S=\binom i2/k\ge1$.
The coefficients of $J_m$ are bounded partial sums of the $g_i$.
Summing the estimate for $b\le1-\epsilon$ gives \eqref{eq:smallprob}.

Return to $\rho=2\log\lambda$ and $G=G_m$.
In the original scale both normalized functions in \eqref{eq:mod}
acquire the factor $r^{2(1-z)}$. For fixed $m$ this preserves the
disc bounds with constants depending on $m$, proving all fixed-order
claims by the same argument.

To track that dependence write $\|H\|_a=\sum_{i\ge0}|[z^i]H|a^i$.
The norm of the extra factor is $r^{2(1+a)}$, so for $0\le j\le4$
\[
 \|G_m^{(j)}\|_a\ll r^{2(1+a)}(1+\log r)^j,\qquad
 G_m(a)\gg r^{2(1-a)} .
\]
The correction costs at most $a\|G_m''\|_a/(2\rho)$, and the product
remainder costs at most
\[
 \frac{a^2\|G_m^{(4)}\|_a+4a\|G_m^{(3)}\|_a+2\|G_m''\|_a}{8\rho^2}.
\]
Since $C_{k-i}/C_k\le a^i$, the other error costs at most
$\|e^{-\rho(z-1)}F_\lambda-G_m\|_a$.
For $w\ge1$ this is $O(r^{2(1+a)}(1+\log w)/w)$ by
\eqref{eq:mod} and Cauchy's bound. Use
$\rho^2(1+\log w)/w\ll(1+\log r)^2$.
For $w<1$, positivity and $W(t)\ll1+t^2$ give
\[
 \|e^{-\rho(z-1)}F_\lambda\|_a
 \le \lambda^{2(1+a)} F_\lambda(1)
 \ll \lambda^{2(1+a)}(1+w^{-2})\ll r^{2(1+a)}.
\]
Here $\rho<2\log r$. Combining the bounds proves both inequalities.
\end{proof}

\paragraph{Why the scale matters.}
If $k\to\infty$ and $r/\lambda\to t_0>0$, then
$V_{k,m}\to W(t_0)$. Indeed $Y\to1$ in mean square,
$t=Y/w\to t_0$ in probability and
$\Pr(M_t>k)\le\mathbb E M_{t_0/2}/k$ for $t\ge t_0/2$.
The bound $W(t)\ll1+t^2$ and the fourth moment of $Y$ justify
taking expectations in $V_{k,m}=\mathbb E[W(t)\Pr(M_t\le k\mid t)]$.
For sufficiently small fixed $t_0>0$, \eqref{eq:diag} gives
$W(t_0)>1$. At $h=0$ and $r\sim t_0 kL$, the original Poisson terms
in \eqref{eq:poiscorr} tend in sum to one since $\rho=O(\log k)$
and $|d_j|\ll(1+\log r)^j$. Thus an order-independent error tending
to zero in that formula cannot cover all linear orders.

The same obstruction applies to the relative formula.
For $j\ge k/2$, Markov's inequality applied to $2^X$ for
$X\sim\operatorname{Pois}(\rho)$ gives $1-a_j\ll\lambda^2 2^{-k/2}$.
Cauchy's bound gives $|g_i|\ll r^{21/5}(10/11)^i$.
Thus $G_m(a)=G_m(1)+o(1)=1+o(1)$ and splitting $Q$ at $i=k/2$
gives $Q=o(1)$. Since $C_k\to1$, we obtain
$R/G_m(a)\to W(t_0)-1>0$.

\par\medskip\noindent\begin{minipage}{\linewidth}\footnotesize
\textbf{AI assistance disclosure.} OpenAI ChatGPT was used for mathematical exploration, proof development, literature searches, drafting and arithmetic checks. AI systems are not authors.
\end{minipage}\par

\begin{thebibliography}{99}
\bibitem{ABL} B.~Alexeev, K.~Barreto, Y.~Li, J.~D.~Lichtman, L.~Price, J.~I.~Shah, Q.~Tang and T.~Tao, \emph{Primitive sets and von Mangoldt chains: Erd\H os Problem \#1196 and beyond}, \href{https://arxiv.org/abs/2605.00301}{arXiv:2605.00301}.
\bibitem{GLW} O.~Gorodetsky, J.~D.~Lichtman and M.~D.~Wong, \emph{On Erd\H os sums of almost primes}, \href{https://doi.org/10.5802/crmath.650}{C. R. Math. \textbf{362} (2024), 1571--1596}.
\bibitem{Agree} A.~Martinevski, \emph{The price of agreement. From local witnesses to a common decision}, preprint, 2026, \href{https://doi.org/10.5281/zenodo.23355648}{doi:10.5281/zenodo.23355648}.
\bibitem{Arithmetic} A.~Martinevski, \emph{The cost of a common choice in arithmetic averages and Dirichlet series}, preprint, 2026, \href{https://doi.org/10.5281/zenodo.25723086}{doi:10.5281/zenodo.25723086}.
\bibitem{BKN} A.~D.~Barbour, E.~Kowalski and A.~Nikeghbali, \emph{Mod-discrete expansions}, \href{https://arxiv.org/abs/0912.1886}{arXiv:0912.1886}.
\bibitem{BM} W.~D.~Banks and G.~Martin, \emph{Optimal primitive sets with restricted primes}, \href{https://arxiv.org/abs/1301.0948}{arXiv:1301.0948}.
\bibitem{Lai} I.~Laib, \emph{New proof and generalization of some results on translated sums over $k$-almost primes}, \href{https://doi.org/10.5802/crmath.552}{C. R. Math. \textbf{362} (2024), 481--486}.
\bibitem{Lic} J.~D.~Lichtman, \emph{Translated sums of primitive sets}, \href{https://doi.org/10.5802/crmath.285}{C. R. Math. \textbf{360} (2022), 409--414}.
\bibitem{Zha} Z.~Zhang, \emph{On a problem of Erd\H os concerning primitive sequences}, Math. Comp. \textbf{60} (1993), 827--834.
\bibitem{SW} A.~Saumard and J.~A.~Wellner, \emph{Log-concavity and strong log-concavity: a review}, Statist. Surv. \textbf{8} (2014), 45--114.
\bibitem{Pad} J.~S.~Padhi, \emph{Monotonicity of Erd\H os sums}, \href{https://arxiv.org/abs/2611.11418}{arXiv:2611.11418}.
\end{thebibliography}
\end{document}